\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{A Symmetric-Matrix Criterion for Generic Global Rigidity of Graph Joins}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For two graphs each having at least $d+1$ vertices, we characterize generic global rigidity of their join in $\mathbb R^d$ by an invertibility test in the intersection of two spaces of symmetric $(d+1)$-by-$(d+1)$ matrices. The test applies to arbitrary internal edges on both sides. When one side is independent it yields an explicit threshold in terms of a space of quadrics attached to the other side.
\end{abstract}
Let $H*F$ be the join, with all cross edges and the original internal edges on either side. Put $m=d+1$. For a graph $H$ on $h$ vertices write $\mathcal B_H$ for the symmetric matrices $P$ with $P_{ij}=0$ on off-diagonal nonedges. Let the entries of $Z\in\mathbb R^{h\times m}$ and $W\in\mathbb R^{s\times m}$ be jointly algebraically independent over $\mathbb Q$. Set
\[
\mathcal C_H=Z^{\mathsf T}\mathcal B_H Z,\qquad
\mathcal C_F=W^{\mathsf T}\mathcal B_F W.
\]
\begin{theorem}
If $h,s\ge m$, then $H*F$ is generically globally rigid in $\mathbb R^d$ if and only if $\mathcal C_H\cap\mathcal C_F$ contains an invertible matrix. If $F$ is independent then the condition is precisely $s>\dim\mathcal C_H^\perp$, with the perpendicular taken in the space of symmetric matrices.
\end{theorem}
\begin{proof}
The stress characterization of Connelly and Gortler--Healy--Thurston \cite{GHT} says that a generic framework on at least $d+2$ vertices is globally rigid exactly when it admits a stress matrix with kernel dimension $m$. Dividing each row of $A=\binom{Z}{W}$ by its last coordinate produces generic affine homogeneous coordinates: the ratios and the last coordinates give an invertible rational change of variables. An invertible diagonal row rescaling $A\mapsto RA$ gives the stress correspondence $\Omega\mapsto R^{-1}\Omega R^{-1}$. Thus we may use $A$ before normalization, requiring $\Omega A=0$ with the prescribed zeros. In the block matrix $\Omega=\left(\begin{smallmatrix}P&T\\T^{\mathsf T}&D\end{smallmatrix}\right)$ the equilibrium constraints read
\[
 T W=-P Z,\qquad T^{\mathsf T}Z=-DW.
\]
They are solvable exactly when $L=Z^{\mathsf T}PZ=W^{\mathsf T}DW$. Write $Z^+=(Z^{\mathsf T}Z)^{-1}Z^{\mathsf T}$ and similarly $W^+$. One solution is
\[
 T=-PZW^+-(Z^+)^{\mathsf T}W^{\mathsf T}D(I-WW^+).
\]

We use a local rational description of the kernel of the linear map
$(P,D)\mapsto Z^{\mathsf T}PZ-W^{\mathsf T}DW$ on the prescribed spaces. Its rank at the algebraically independent point is maximal. On a neighborhood where a fixed maximal minor stays nonzero, Gaussian elimination expresses all solutions rationally in $(Z,W)$ and linearly in free variables. Consequently the maximum rank $r$ of attainable $L$ cannot increase in this neighborhood: after clearing denominators, the coefficients of all $(r+1)$-minors as polynomials in free variables vanish identically if they vanish at the generic point. Similarly, if $\det P\det D\det L$ is nonzero for some nearby solution then some coefficient of its numerator is a nonzero polynomial, so the same product is nonzero for some solution at the generic point.

If $L$ is invertible, the derivative of $W\mapsto W^{\mathsf T}DW$ is surjective: for symmetric $B$ use $\dot W=WL^{-1}B/2$. Perturb $P,D$ to $P+tI,D+tI$ and solve the equality by the implicit function theorem, fixing $Z$ and varying $W$. For small $t$ outside a finite set, all of $P,D,L$ are invertible. The preceding rational argument gives this simultaneous invertibility at the original generic point. Now $T=-PZL^{-1}W^{\mathsf T}D$ meets both equilibrium constraints, and the Schur complement of $P$ is $D-DWL^{-1}W^{\mathsf T}D$. As $D$ is invertible its kernel is exactly $\operatorname{col}W$. Therefore $\dim\ker\Omega=m$.

Conversely, suppose the maximum $r$ is smaller than $m$. Take a maximum-rank $L$ and any witnesses $P,D$, and put $U=\ker L$. For every nonzero $a\in U$ and every common value $L'$, we have $a^{\mathsf T}L'a=0$. Indeed, compress $L+tL'$ to a nondegenerate $r$-space for $L$ together with $a$ and differentiate the vanishing determinant at $t=0$. Orthogonal complementation in the symmetric matrices thus gives $aa^{\mathsf T}=Q_H+Q_F$, where $Q_H\perp\mathcal C_H$ and $Q_F\perp\mathcal C_F$. Neither summand can be zero: for instance $aa^{\mathsf T}\perp \mathcal C_H$ would, by using all diagonal $P'$, imply $Za=0$.

Keep the free variables in the rational description fixed and vary $Z$ alone. Since the attained rank cannot increase nearby, the same determinant derivative implies $a^{\mathsf T}\dot La=0$. Also $\dot L\in\mathcal C_F$, and the term $Z^{\mathsf T}\dot P Z$ is in $\mathcal C_H$. It follows that for every $\dot Z$,
\[
 0=\operatorname{tr}(Q_H\dot L)=2\langle PZQ_H,\dot Z\rangle.
\]
Thus $PZQ_H=0$, and varying $W$ similarly gives $DWQ_F=0$. Write $U_H=\ker(PZ)$, $U_F=\ker(DW)$. These are nonzero subspaces of $U$, and for every $a\in U$ the above decomposition lies in matrices with images in $U_H,U_F$ respectively. If both subspaces were proper, choose $a$ outside their union, then choose $b,c$ annihilating $U_H,U_F$ respectively with $b^{\mathsf T}a,a^{\mathsf T}c\ne0$. Symmetry yields $b^{\mathsf T}(Q_H+Q_F)c=0$, a contradiction. Hence one equals $U$. Their intersection contains a nonzero $v$. Every compatible stress then kills $\binom{Zv}{0}$, independently of its cross block, and this vector does not belong to $\operatorname{col} A$ since $W$ has full column rank. This rules out full stress rank for maximum-rank common values. For any other stress, add a small multiple of one realizing maximum $r$. The resulting common value has rank $r$ outside finitely many multiples, and the deficient stress rank passes to the limit. This proves necessity.

Finally, when $F$ is independent, $D$ is diagonal. If $t=\dim\mathcal C_H^\perp$, any at most $t$ of the $s$ evaluations $Q\mapsto w_j^{\mathsf T}Qw_j$ are independent on this space: all such evaluations span its dual, so independence is given by nonvanishing minors on generic rows. For $s\le t$, this forces $D=0$. For $s>t$ each evaluation belongs to the span of the others, so compatibility admits a diagonal $D$ with every entry nonzero (each coordinate is nontrivial on the solution space, so avoid the finite union of coordinate hyperplanes). We may impose maximum rank of $L$ simultaneously. If $r<m$, then the above $DWQ_F=0$ and the full column rank of $DW$ contradict $Q_F\ne0$.
\end{proof}

\paragraph{Scope and checks.}
If both sides are independent, then $\dim\mathcal C_H^\perp=\max(0,\binom{d+2}{2}-h)$ and the threshold agrees with the complete bipartite theorem \cite{CGT}. If $h=m$, a change of basis reduces $Z$ to $I$, and the threshold counts the nonedges of $H$; for example $P_5$ joined to an independent set in dimension four has threshold $s=7$ within $s\ge5$. The complete multipartite case has its own explicit combinatorial tests \cite{mult}; here the test allows arbitrary internal graphs and is stated as a generic matrix criterion, not as such a count formula.

\noindent AI tools used: ChatGPT
\end{document}